\documentclass[11pt,reqno]{amsart}
\usepackage{kiwi}
\RequirePackage[unicode,bookmarksnumbered,pdfdisplaydoctitle,
  colorlinks,allcolors=kiwilink]{hyperref}
\newcommand{\kiwititle}[2]{\title[#1]{#2}\hypersetup{pdftitle={#2}}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\declaration}[1]{\par\addvspace{\smallskipamount}%
  \noindent\textit{#1.}\enspace\ignorespaces}
\newcommand{\provenance}{\declaration{Provenance and use of AI}}
\newcommand{\funding}{\Needspace{3\baselineskip}\declaration{Funding and competing interests}}
\newcommand{\doiref}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\kiwirunningheads

\kiwititle{Exponential Riesz bases on convex bodies}{Exponential Riesz bases on convex bodies and the symmetry of facets}
\kiwiauthor
\date{January 2, 2027}

\begin{document}
\begin{abstract}
If a convex body admits a Riesz basis of exponentials, then it is a centrally symmetric polytope and every facet is centrally symmetric. Together with the theorem of Debernardi and Lev this characterizes the admissible bodies in dimensions two and three. Using Ortega-Cerdà's stationary spectral projections, we exclude nonclosed radial cones by comparing two orders of limits. A trace identity across a supporting plane forces opposite facets to have equal area. A second comparison, using a trace along a ridge, gives equal ridge volumes within each facet.
\end{abstract}
\maketitle

\section{Introduction}

An orthogonal basis of exponentials imposes strong symmetry conditions on a convex body. How much symmetry survives when one asks only for stable reconstruction from frequency coefficients?

Let $K\subset\mathbb R^d$ be a convex body, a compact convex set with nonempty interior $\Omega$. We use Lebesgue measure, so $L^2(K)=L^2(\Omega)$ up to null sets. An exponential Riesz basis for $K$ is a family $(e^{2\pi i\lambda\cdot x})_{\lambda\in\Lambda}$, for a countable $\Lambda\subset\mathbb R^d$, whose synthesis operator extends to a bounded isomorphism of $\ell^2(\Lambda)$ onto $L^2(K)$.

\begin{theorem}\label{thm:main}
Let $d\ge2$. If $K$ has an exponential Riesz basis, then $K$ is a centrally symmetric polytope and every facet of $K$ is centrally symmetric.

In dimensions two and three these conditions are also sufficient. The bodies with an exponential Riesz basis are exactly the centrally symmetric polygons in the plane and the zonotopes in dimension three.
\end{theorem}

A zonotope is a finite Minkowski sum of segments. The contribution of this paper is the necessity direction of Theorem~\ref{thm:main} in every dimension $d\ge2$. Sufficiency in dimensions two and three follows from the existence theorem of Debernardi and Lev~\cite{ref1} for zonotopes. Earlier constructions include centrally symmetric polygons with lattice vertices~\cite{LR} and lattice multi-tiles~\cite{GL,Kol15}. In particular, Grepstad and Lev~\cite[Corollary 3]{GL} proved that the symmetry conditions in Theorem~\ref{thm:main} suffice in every dimension when the vertices of the polytope lie in a lattice. As they observe, this class includes non-zonotopes in every dimension $d\ge4$.

For general measurable sets, Kozma, Nitzan and Olevskii~\cite{KNO} constructed a set without an exponential Riesz basis. The disk and the triangle were prominent open cases
\cite[Section~1.1]{ref1}, \cite[Section~1]{KNO}.
Ortega-Cerdà~\cite[Theorems~1.1 and~7.1, Corollary~8.1 and Remark~7.2]{ref2}
excludes balls, bounded convex open sets with $C^2$ boundary,
triangles and convex polygons with an unpaired edge. Wan~\cite[Theorem 1.1]{ref3} excludes balls and convex polytopes with an unpaired facet, among other sets.

For orthogonal exponential bases, the symmetry of the body goes back to Kolountzakis~\cite{Kol} and that of the facets of a polytope to Greenfeld and Lev~\cite{GrL}. Lev and Matolcsi~\cite{ref4} characterized convex bodies admitting such a basis by translational tiling. For the weaker requirement of a complete minimal system see Ortega-Cerdà~\cite[Theorem 9.1]{ref2}.

This paper presents the proofs from my two notes~\cite{First} on the body and its facets, merged into my repository on 14 December 2026 (commit \texttt{3118f7bb}). The same necessity theorem and the classifications in dimensions two and three appear in S.~Chen~\cite[Theorem 1]{Chen}, posted on 18 December, and in M.~Chen and Zheng~\cite[Theorem 1.1]{CZ}, posted on 20 December and dated 13 December on the title page. Like the proof here, both arguments compare two orders of limits of projections to establish polytopality. For the facets, both take traces of differences of projections
whose individual traces may be infinite. Both use estimates for
spectral half-space projections uniform in the number of vectors
\cite[Lemma~5.3]{Chen}, \cite[Lemma~3.2]{CZ}. The trace identity
of Lemma~\ref{lem:trace} also appears in~\cite[(4.3)]{Chen}.
S.~Chen~\cite[Theorem~3]{Chen} proves a cancellation identity
for signed face volumes along flags of every length, even for
nonconvex polyhedral sets with an exponential Riesz basis. Both papers treat products, with a bounded
measurable factor in~\cite[Proposition~A.1]{Chen} and with an
interval in~\cite[Theorem~1.2]{CZ}. Starting from the regular $24$-cell, S.~Chen~\cite[Theorem 2]{Chen} constructs four-dimensional polytopes with trapezoidal two-faces that admit an exponential Riesz basis but no translational multi-tiling of any finite level.

Antezana, Liehr, Ortega-Cerdà and Taylor~\cite{ALOT} give a Lean proof of the full equivalence registered in Palomar on 20 December 2026.
The first commit of their repository is dated 19 December. For every $d\ge1$, a convex set of positive Lebesgue measure in $\mathbb R^d$ admits an exponential Riesz basis if and only if its closure is a centrally symmetric polytope with centrally symmetric facets.

\subsection{Outline of the proof}
Ortega-Cerdà associates to a basis a stationary action with joint spectral measure $E$. For almost every translation parameter $t$, the cutoff $E(\Omega-t)$ lies at operator norm distance at most $\gamma<1$ from a projection $M_t$ varying continuously in norm. Consequently two limiting cutoffs at the same parameter cannot have strictly nested ranges. At a point with a nonclosed radial cone we can approach a missing ray by feasible rays. Sending the angular deviation to zero before the distance to the point gives a smaller cutoff than reversing the limits. The constant function, at frequency zero, detects the strict inclusion. This forces polytopality.

As $t$ crosses a supporting plane, one facet enters the cutoff and its opposite leaves. Projection onto the range of $M_t$ identifies the two limiting spaces. Removing their common part gives a partial isometry exchanging the facet projections. A trace identity along the plane then gives equal areas, hence central symmetry by Minkowski uniqueness.

For a ridge, a face of codimension two, we move within the facet across the ridge. Other facets can enter or leave during this motion. We show that their contribution to the change in the partial isometry is compact relative to a trace along the ridge. The key estimate controls a matrix of conditional inner products under half-space projections, uniformly in the size of the matrix. A kernel comparison then balances the signed traces of the changes on both sides. Evaluating these traces gives equal volumes for opposite ridges within each facet, so Minkowski uniqueness applies once more.

\section{Stationary comparison}

We use the following form of Ortega-Cerdà's stationary construction~\cite[Sections 2--5]{ref2}. Throughout the proof of necessity we assume the basis hypothesis of Theorem~\ref{thm:main}.

\begin{proposition}[Stationary comparison]\label{prop:stationary}
There are a compact metrizable probability space $(X,\mu)$ with a continuous measure-preserving $\mathbb R^d$-action $\tau_y$ and a strongly continuous unitary representation
\[
 H=L^2(X,\mu),\quad U_y f=f\circ\tau_y
   =\int e^{2\pi i y\cdot\theta}\,dE(\theta) f .
\]
Here $E$ is the joint spectral measure and $E(\{0\})\mathbf1=\mathbf1$ for the constant unit vector. There are norm-continuous orthogonal projections $M_t$ on $H$ given by
\begin{equation}\label{eq:integral}
 M_t f=\int_{\mathbb R^d} e^{2\pi i t\cdot y} B_y U_y f\,dy,
\end{equation}
where $B_y$ is multiplication by a bounded function on $X$, continuous in $y$ in operator norm with compact support in $y$. For a fixed $\gamma<1$,
\begin{equation}\label{eq:stationary}
 P_t=E(\Omega-t),\qquad \|P_t-M_t\|\le\gamma
 \quad (t\in\mathcal G),
\end{equation}
where $\mathcal G\subset\mathbb R^d$ is a conull Borel set.
\end{proposition}
\begin{proof}
The domain $\Omega$ is bounded with null boundary. The action is $\tau_y\Gamma=\Gamma+y$ in \cite[(3.4)]{ref2} and the projections are given by \cite[(5.6)]{ref2}. Invariance of constants gives the stated atom at zero. Formula \eqref{eq:integral} gives norm continuity by integrating the difference of the scalar phases against $\|B_y\|$.

To identify the cutoff in \cite[Proposition 5.2]{ref2}, let $\kappa$ be the sum of the scalar spectral measures of a dense sequence of unit vectors with positive summable weights. Its null sets are exactly the $E$-null sets. By \cite[Proposition 4.1]{ref2}, $\partial\Omega-t$ is $\kappa$-null on a conull set of parameters. There the uniformly bounded symbols in \cite[(4.10)]{ref2} converge to $1_\Omega(t+\theta)$ for $\kappa$-almost every $\theta$. Dominated convergence for each scalar spectral measure identifies the strong limit with $P_t$. The estimate \cite[(5.13)]{ref2} gives \eqref{eq:stationary} on taking the intersection of the conull sets.
\end{proof}

We call the parameters in $\mathcal G$ good. If $t_j\to t$ through good parameters and $P_{t_j}\to P$ strongly, then
\[
 \|(P-M_t)f\|=\lim_j\|(P_{t_j}-M_{t_j})f\|\le\gamma\|f\|.
\]
This reasoning also applies to limits of projections obtained in a previous limiting step. Throughout, uniformly bounded symbols converging pointwise $\kappa$-almost everywhere give strong convergence by the same spectral argument.

\begin{lemma}\label{lem:nesting}
If orthogonal projections $P,Q$ are each within distance $\gamma<1$ of the orthogonal projection $M$, their ranges cannot be strictly nested.
\end{lemma}
\begin{proof}
For $f\in\operatorname{Ran}P$,
$\|Mf\|^2=\|f\|^2-\|(P-M)f\|^2\ge(1-\gamma^2)\|f\|^2$.
The same bound with $P,M$ exchanged applies to the adjoint of $M:\operatorname{Ran}P\to\operatorname{Ran}M$. The map thus has closed dense range and is an isomorphism. The same is true with $Q$ in place of $P$. If one domain strictly contained the other, injectivity on the larger would contradict surjectivity on the smaller.
\end{proof}

\section{Feasible rays and the order of the limits}

\begin{proposition}\label{prop:poly}
Every convex body satisfying the basis hypothesis is a polytope.
\end{proposition}
\begin{proof}
The radial cone at $p\in K$ consists of the rays through $K-p$. If all such cones are closed, then $K$ is a polytope by Shapiro and Nemirovski~\cite[Lemma 1]{SN}. See also Klee~\cite[Proposition 5.8]{Klee}. Suppose the conclusion fails. There are $p\in K$ and $e\in\mathbb R^d$ with
\[
 e\in\overline{\mathcal C_p}\setminus\mathcal C_p,\qquad \mathcal C_p=\{\lambda(x-p):\lambda\ge0,\ x\in K\}.
\]
In particular $p+te\notin K$ for every $t>0$.

We choose $v$ with $p+v\in\Omega$ such that $p+t(e+rv)\in\mathcal G$ for almost every pair $t,r>0$. This is possible by Fubini, since for each positive pair the map from $v$ to this parameter is invertible affine. For fixed $r>0$, write $e_j=\lambda_j(x_j-p)\to e$ with $x_j\in K$ and $\lambda_j\ge0$. For large $j$ the point $z_j=p+v+(e-e_j)/r$ belongs to $\Omega$. Then
\[
 p+t(e+rv)=(1-t(\lambda_j+r))p+t\lambda_j x_j+tr z_j\in\Omega
\]
whenever $0<t<1/(\lambda_j+r)$.

For $q=p+\theta$ put
\[
 J_q(t,r)=1_\Omega(q+t(e+rv)),\quad
 A(\theta)=\lim_{t\downarrow0}\lim_{r\downarrow0}J_q(t,r),\quad
 B(\theta)=\lim_{r\downarrow0}\lim_{t\downarrow0}J_q(t,r).
\]
Both iterated limits exist for every $\theta$ and $A\le B$. To see this, consider the two orders separately.

\begin{itemize}
\item At fixed $t$ the inner limit for $A$ is one exactly when $q+te\in K$ and $q+te+u v\in\Omega$ for some $u>0$. This uses the interval property and convexity between a point of $K$ and an interior point. These two conditions together select an interval of $t>0$ by convexity, possibly empty. Thus the outer limit exists.
\item At fixed $r$ the inner limit for $B$ is one exactly when $q\in K$ and some $q+t(e+rv)$ is in $\Omega$ for $t>0$. For $q\in K$, the feasible slopes $r$ form an interval because $e+rv$ must lie in the convex cone of positive multiples of $\Omega-q$. Hence this outer limit also exists.
\item If $A=1$, closedness gives $q\in K$. Fix $t>0$ for which the first inner limit is one. Then $q+t(e+rv)\in\Omega$ for all sufficiently small $r>0$. The criterion for the other inner limit now gives $B=1$.
\end{itemize}

At $\theta=0$ we have $A(0)=0$ because the missing ray never enters $K$. In the other order the preceding convex combination gives $B(0)=1$. All limiting symbols are Borel since the limits can be taken along numerical sequences.

For almost every fixed $t>0$, Fubini supplies a sequence $r_j\downarrow0$ of good pairs. By the spectral theorem the projections $P_{p+t(e+r_jv)}$ converge strongly to the projection with symbol $\lim_{r\downarrow0}J_{p+\theta}(t,r)$. Its distance to $M_{p+te}$ is at most $\gamma$. Taking $t\downarrow0$ along a sequence of these admissible $t$'s gives $\|A(E)-M_p\|\le\gamma$, where $A(E)=\int A(\theta)\,dE(\theta)$.

For almost every fixed $r>0$ we may instead take $t_j\downarrow0$ through good pairs. Now the limiting parameter is already $p$. Thus the projection with symbol $\lim_{t\downarrow0}J_{p+\theta}(t,r)$ lies within $\gamma$ of $M_p$. Taking $r\downarrow0$ through these values gives $\|B(E)-M_p\|\le\gamma$. But $A(E)\le B(E)$ and only the latter fixes the constant vector. This contradicts Lemma~\ref{lem:nesting}.
\end{proof}

\section{Exchange across parallel supporting planes}
\label{sec:exchange}

By Proposition~\ref{prop:poly}, $K$ is a polytope. Fix a facet in the supporting plane through $p$, inward unit normal $\eta$, tangent space $L=\eta^\perp$, and width $a>0$ in this direction. Write the two relatively open facets parallel to $L$ as
\[
 p+F,\quad p+a\eta+F',\qquad F,F'\subset L,
\]
taking $F'=\varnothing$ if the opposite support face has smaller dimension. We prove $|F|=|F'|$ in $(d-1)$-dimensional Lebesgue measure.

\begin{lemma}[Exchange of facets]\label{lem:exchange}
For almost every $s\in L$, with $t=p+s$, the projections
\[
 C_s=E(\Omega-t),\quad A_s=E(F-s),\quad D_s=E(a\eta+F'-s)
\]
are pairwise orthogonal, and
\begin{equation}\label{eq:crossing}
 P_s^+=C_s+A_s,\qquad P_s^-=C_s+D_s,\qquad
 \|P_s^\pm-M_{p+s}\|\le\gamma .
\end{equation}

On $\mathcal K=L^2(L,ds;H)$ let $C,A,D,P^\pm$ denote the operators acting fiberwise by the displayed projections and let $M$ have fibers $M_{p+s}$. There is a decomposable partial isometry $V$ satisfying
\begin{equation}\label{eq:exchange}
 V^*V=A,\qquad VV^*=D
\end{equation}
and commuting with every operator commuting with $M,P^\pm,A,D$.
\end{lemma}
\begin{proof}
Apart from the two relative interiors displayed above, all boundary points lie in a finite union of affine hyperplanes not parallel to $L$. Thus for each $\theta$ this remaining boundary is met by $p+s+\theta$ on a Lebesgue-null set of $s$. Fubini with $\kappa$ applies. For almost every $s$, approach $p+s$ from either side by good parameters $p+s+h\eta$ as $h\to0^\pm$, possible by Fubini with ambient Lebesgue measure. The cutoff symbols then converge $\kappa$-a.e. to the stated ones. The parameter $s$ ranges over the whole plane, a fact we use again at the ridge.

These fields of projections are measurable by joint Borel functional calculus and separability. The uniform estimates \eqref{eq:crossing} therefore hold on $\mathcal K$. The map $M:\operatorname{Ran}P^-\to\operatorname{Ran}M$ is an isomorphism by the proof of Lemma~\ref{lem:nesting}. Its product with its adjoint is $MP^-M$ on $\operatorname{Ran}M$, bounded below there by $(1-\gamma^2)I$. Hence
\[
 \Lambda_0=P^- M(MP^-M+I-M)^{-1}M P^+
\]
restricts to the isomorphism $(M|_{\operatorname{Ran}P^-})^{-1}M|_{\operatorname{Ran}P^+}$. It fixes $\operatorname{Ran}C$ pointwise. Passing to the quotients by that common range gives an isomorphism represented in the orthogonal complements by
\[
 D\Lambda_0 A:\operatorname{Ran}A\longrightarrow\operatorname{Ran}D.
\]
Its polar partial isometry, extended by zero on $\ker A$, is $V$. Both decomposability and the commutation assertion follow from the formula and functional calculus.
\end{proof}

\section{Tangential covariance}
\label{sec:covariance}

Our next task is to extract the areas of the facets from \eqref{eq:exchange}. The projections $A_s$ and $D_s$ may have infinite rank. To obtain a finite quantity we integrate matrix coefficients along $L$. The two projections act on different normal eigenspaces, so we first put them on the same space.

Denote by $H_\lambda\subset H$ the normal eigenspace
\[
 U_{h\eta} f=e^{2\pi i h\lambda} f\quad(h\in\mathbb R).
\]
Equivalently it is the spectral subspace $\theta\cdot\eta=\lambda$. Write $\mathcal I$ for the normal-invariant sigma algebra (modulo null sets), so $H_0=L^2(X,\mathcal I,\mu)$. It is preserved by every tangent translation. In particular $A$ is supported on $L^2(L,ds;H_0)$ and $D$ on $L^2(L,ds;H_a)$.

We take the Fourier transform from $s$ to $x\in L$ with kernel $e^{-2\pi i s\cdot x}$. For each $b\in L^\infty(X,\mathcal I,\mu)$ form the multiplication operator in these coordinates
\[
 (R_b \psi)(x,\omega)= b(\tau_x\omega)\psi(x,\omega).
\]

\begin{lemma}[Tangential covariance]\label{lem:covariance}
The Fourier conjugates of $M,P^\pm,A,D$ and $V$ commute with every $R_b$. There exists $u\in H_a$ with $|u|\in\{0,1\}$ almost everywhere and $H_a=uH_0$. With $u$ acting by multiplication,
\[
 W=\bar u V|_{L^2(L,ds;H_0)}
\]
is a decomposable partial isometry on $L^2(L,ds;H_0)$ with initial projection $A$ and final projection $\bar u D u$ restricted to this space. Its Fourier conjugate commutes with every $R_b$.
\end{lemma}
\begin{proof}
Under the Fourier transform, the operator
\[
 \psi_s\longmapsto e^{2\pi i s\cdot y}U_y\psi_s
\]
becomes $\psi(x,\omega)\mapsto\psi(x-y_L,\tau_y\omega)$, where $y_L$ is the tangential component of $y$. The two possible orders of composition with $R_b$ introduce the respective factors
\[
 b(\tau_x\omega)\quad\text{and}\quad
 b(\tau_{x-y_L}\tau_y\omega)=b(\tau_{x+(y\cdot\eta)\eta}\omega).
\]
They agree almost everywhere by normal invariance and Fubini. The joint Borel spectral calculus of these twisted translations consists of multipliers by bounded Borel functions of $s+\theta$, giving the assertion for each spectral cutoff used in Lemma~\ref{lem:exchange}. For $M$, apply \eqref{eq:integral}, since each $B_y$ is also a multiplier in the $(x,\omega)$ coordinates. Consequently $V$ has the same commutations.

To construct $u$, choose a countable dense sequence $(h_k)$ in $H_a$. At each point where some $h_k$ is nonzero, use the phase of the first such $h_k$, and put $u=0$ elsewhere. The partition into these sets is normal-invariant since every $|h_k|$ is invariant. Thus $u\in H_a$ and $u H_0\subseteq H_a$. Every $f\in H_a$ vanishes almost everywhere on $\{u=0\}$ by density. Since $\bar u f\in H_0$ and $u\bar u f=f$, the reverse inclusion holds as well.

Multiplication by $\bar u$ is consequently isometric from $H_a$ into $H_0$. The range of $V$ consists of $H_a$-valued sections. Composing with this isometry preserves its initial projection and conjugates its final projection to $\bar u D u$. Multiplication by $\bar u$ commutes with the Fourier transform in $s$ and with $R_b$, so the assertion for $W$ follows.
\end{proof}

\section{An elementary trace identity}

\begin{lemma}\label{lem:trace}
For any bounded decomposable $W=(W_s)$ on $L^2(L,ds;H_0)$ whose Fourier conjugate $\widetilde W$ commutes with the $R_b$ above,
\begin{equation}\label{eq:trace}
 \int_L \|W_s\mathbf1\|^2\,ds
 =
 \int_L \|W_s^*\mathbf1\|^2\,ds
\end{equation}
if the left side is finite.
\end{lemma}
\begin{proof}

Let $k(x,\omega)$ be the $L^2$ Fourier transform of $W_s\mathbf1$, and set
\[
 k^\sharp(v,\omega)=\overline{k(-v,\tau_v\omega)}.
\]
These have equal $L^2$ norm by invariance, and both take values in $H_0$ as functions of the second variable. For scalar $\phi\in C_c^\infty(L)$, Fourier transformation and the commutation give
\[
 \widetilde W(R_b(\phi\mathbf1))(x,\omega)
 = b(\tau_x\omega)\int_L k(x-y,\omega)\phi(y)\,dy .
\]
Pair with $\psi(x)\mathbf1$ for scalar $\psi\in C_c^\infty(L)$. In the integral change $\omega$ to $\tau_{y-x}\omega'$ so that the multiplier becomes $b(\tau_y\omega')$. This proves
\[
 \widetilde W^*(\psi\mathbf1)(y,\omega')
   =\int_L k^\sharp(y-x,\omega')\psi(x)\,dx .
\]
All these pairings are absolutely integrable by compact support and Cauchy–Schwarz. The right side is $L^2$ by convolution with an $L^1$ function. The tested $R_b(\phi\mathbf1)$ span a dense subspace since they are the images of a dense tensor span under the unitary $\xi(x,\omega)\mapsto\xi(x,\tau_x\omega)$, with inverse using $-x$. These changes of variables on the original probability space preserve the normal-invariant sections since the actions commute. Returning by inverse Fourier transform gives
\[
 \check\psi(s)\,W_s^*\mathbf1
  =\check\psi(s)\,\mathcal F^{-1}k^\sharp(s).
\]
Taking a test function of nonzero integral makes $\check\psi$ nonzero on a neighborhood of the origin. Modulating by a countable dense set translates this neighborhood to cover $L$. Thus outside a single null set we can cancel a nonzero $\check\psi(s)$, giving $W_s^*\mathbf1=\mathcal F^{-1}k^\sharp(s)$. Plancherel now gives \eqref{eq:trace}.
\end{proof}

\section{Area balance}

\begin{proposition}\label{prop:area}
Every facet has a parallel opposite facet of the same area, and $K$ is centrally symmetric.
\end{proposition}
\begin{proof}
We apply Lemma~\ref{lem:trace} to the partial isometry $W$ of Lemma~\ref{lem:covariance}. Since the spectral measure of $\mathbf1$ is a unit atom at zero, $\langle A_s\mathbf1,\mathbf1\rangle=1_F(s)$. In particular the left side of \eqref{eq:trace} is finite. Using \eqref{eq:exchange} and Fubini gives
\[
 \begin{aligned}
 |F|&=\int_L \langle A_s\mathbf1,\mathbf1\rangle\,ds
       =\int_L \|W_s\mathbf1\|^2\,ds\\
 &=\int_L\|W_s^*\mathbf1\|^2\,ds
       =\int_L \langle D_s u,u\rangle\,ds
       =|F'|\,\|u\|^2\le |F'|.
 \end{aligned}
\]
In the last equality the spectral measure of $u$ is supported on $\theta\cdot\eta=a$, and for each such frequency the set of $s$ with $\theta\in a\eta+F'-s$ has measure $|F'|$. Thus the opposite facet exists, and repeating from that side proves equality of areas.

The surface area measures of $K$ and $-K$ therefore agree. Minkowski's uniqueness theorem~\cite{Schneider} gives $-K=K+z$ for some $z$, so $-z/2$ is a center of symmetry.
\end{proof}

\section{A trace along a ridge}\label{sec:ridge}
For $d\ge3$ we now pass from a facet to a ridge. The one-dimensional normal direction of Section~\ref{sec:exchange} becomes a two-dimensional normal plane $G$, and $L=G^\perp$ now runs along the ridge. In the geometric application $F,F'$ will denote the actual relatively open facets, with inward normal $n$ at $F$, and $m$ will denote the inward ridge normal within $F$. The stationary action, spectral measure and comparison projections remain those of Proposition~\ref{prop:stationary}.

For the moment fix any such plane $G$, write $y=y_L+y_G$, and consider parameters $p+s$ with $p\in\mathbb R^d$ fixed and $s\in L$. On
\[
 \mathcal K=L^2(L,ds;L^2(X,\mu))
\]
the twisted translations $T_y=e^{2\pi i s\cdot y}U_y$ have joint spectral variable $s+\theta$. Their spectral projections for Borel sets $\Delta$ act fiberwise by $E(\Delta-s)$. Write $M$ for the operator with fibers $M_{p+s}$.

A ridge projection fixes two normal frequencies but allows a band of tangential frequencies. The corresponding subspace may have infinite Hilbert space dimension even for a bounded band. We will measure its size relative to the algebra fixed by normal translations. The construction uses two traces. We first specify the trace on the algebra of tangential translations and multipliers, then construct the relative trace in Section~\ref{sec:dimension}.

After Fourier transformation in $s$ with kernel $e^{-2\pi i s\cdot x}$, the space $\mathcal K$ is the trace Hilbert space $L^2(N,\tau)$ of the crossed product
\[
 N=L^\infty(X,\mu)\rtimes L .
\]
Left multiplication by $b\in L^\infty(X)$ is ordinary multiplication in $\omega\in X$. The group unitaries $l_w$, $w\in L$, act by
\[
 (l_w f)(x,\omega)=f(x-w,\tau_w\omega).
\]
The subscript distinguishes the action $\tau_w$ from the canonical normal faithful semifinite trace $\tau$. The latter has normalization
\[
 \left\|\int b_w l_w\,dw\right\|_{2,\tau}^2
 =\int_L\|b_w\|_{L^2(X)}^2\,dw.
\]
To check this realization, the product and adjoint on bounded compactly supported kernels are
\[
 (b*c)(x,\omega)=\int b(w,\omega)c(x-w,\tau_w\omega)\,dw,\qquad
 b^*(x,\omega)=\overline{b(-x,\tau_x\omega)}.
\]
The adjoint preserves the Hilbert norm, convolution acts boundedly from each side and products are dense by group approximate identities. Thus the trace formula is equivalently obtained from the Hilbert-algebra theorem~\cite{Takesaki}. The spectral projections of $l_w$ for a set of tangential frequencies of finite measure have trace that measure by Plancherel.

The trace $\tau$ just constructed counts a whole tangential band without resolving its normal frequencies. We now introduce the normal action in order to separate them.

The normal action $\sigma_g$, $g\in G$, on $N$ applies $U_g$ to the coefficients of these kernels and fixes each $l_w$. It preserves the trace. In this representation
\begin{equation}\label{eq:translation}
 T_y f=l_{y_L}\sigma_{y_G}(f).
\end{equation}
For a subspace $J\subseteq G$, let $E_J$ denote the trace-preserving conditional expectation onto $N^J$, the fixed algebra under $\sigma|_J$. This notation with a subscript is distinct from the spectral measure $E$. The trace on the fixed algebra is semifinite since the finite-trace tangential spectral bands increase to $1$. This permits the use of the trace-preserving conditional expectation theorem~\cite{Takesaki}. On $L^2$ the expectation is orthogonal projection onto the invariants. To see the identification of that range with $L^2(N^J)$, approximate an invariant vector $f$ by the bounded invariant truncations $f1_{[0,k]}(|f|)$. On $L^1$ the expectation acts by restriction of normal functionals. In particular $E_J$ commutes with all $\sigma_g$, and for two different lines $\alpha,\beta$ in $G$,
\begin{equation}\label{eq:expectation}
 E_\alpha E_\beta=E_G .
\end{equation}
The two projections on $L^2$ commute by the mean ergodic theorem for the commuting actions. Their common range consists of vectors fixed by the span of the two lines, namely $G$. For bounded $x\in N$, let $Q_k$ be tangential spectral bands of finite measure increasing to $1$. Then $Q_k x Q_k$ belongs to $L^2(N)$ and converges boundedly and strongly to $x$. Applying the identity to these compressions and taking ultraweak limits proves it on $N$ by normality. The same argument applies with $\alpha,\beta$ reversed. Passing to preadjoints therefore gives \eqref{eq:expectation} on $L^1(N)$, since each conditional expectation acts on the predual by the same expectation under the trace pairing.

We use the trace $L^p$ spaces, Hölder's inequality and spectral truncation as in~\cite{FK}, and the commutant theorem for left and right multiplication on the trace Hilbert space~\cite{Takesaki}. Matrix amplifications use the unnormalized matrix trace.

Put $N_0=N^G$. We work in the commutant $\mathcal A$ of right multiplication by $N_0$ on $\mathcal K$. The left multipliers from $N$ belong to $\mathcal A$. So do the $T_y$ by \eqref{eq:translation}, since $\sigma_{y_G}$ fixes the right factors, and hence also their spectral projections. Finally \eqref{eq:integral} gives the strong integral $M=\int e^{2\pi i p\cdot y}B_y T_y\,dy$ in $\mathcal A$.

\section{Relative dimension}
\label{sec:dimension}

\begin{proposition}[Relative trace]\label{prop:dimension}
There is a normal faithful semifinite trace $\mathrm{Tr}$ on $\mathcal A$ with the following normalization. If $q\in N_0$ is a projection with $\tau(q)<\infty$, the range projection of any right $N_0$-linear isometry $qL^2(N_0)\to\mathcal K$ has trace $\tau(q)$.

If $P\in\mathcal A$ is a projection of infinite trace, then for every $R>0$ there is a finite family $f_1,\ldots,f_k\in P\mathcal K$ and projections $q_i\in N_0$ with $R<\sum_i\tau(q_i)<\infty$ such that
\begin{equation}\label{eq:orthogonal}
 E_G(f_i^*f_j)=\delta_{ij}q_i .
\end{equation}
\end{proposition}
\begin{proof}
Every nonzero closed right $N_0$-invariant subspace contains the range of such an isometry with $q\ne0$. We call this range a copy of $qL^2(N_0)$. Given a nonzero vector $f$ in the subspace, $h=E_G(f^*f)\in L^1(N_0)_+$ satisfies $\tau(h)=\|f\|_2^2>0$. Thus for some $\epsilon>0$ the spectral projection $q=1_{[\epsilon,\epsilon^{-1}]}(h)$ is nonzero and $\tau(q)\le\tau(h)/\epsilon$. The vector $v=f h^{-1/2}q$ lies in the same subspace and satisfies $E_G(v^*v)=q$. For $b\in N_0$ we have $\|vb\|_2^2=\tau(b^*qb)$, so $qb\mapsto vb$ extends to the desired isometry. By applying this argument to the orthogonal complement of a maximal orthogonal family of copies we obtain
\[
 \mathcal K\simeq\bigoplus_i q_i L^2(N_0)
\]
as right modules, with countably many summands by separability. The commutant theorem identifies $\mathcal A$ with a corner of $\mathcal B(\ell^2)\,\overline\otimes\, N_0$. Restrict the product trace to this corner. Any other isometry from $qL^2(N_0)$ is represented by a column of left multipliers with initial projection $q$, so its range has the prescribed trace by traciality.

Apply the same decomposition to $P\mathcal K$. Normality and the normalization just proved show that the sum of the $\tau(q_i)$ over all its copies is infinite. Choose a finite subfamily with sum greater than $R$ and let $f_i$ be the image of $q_i$ in the $i$th copy. For $b\in N_0$, orthogonality of the copies and right linearity give
\[
 \tau\big(E_G(f_i^* f_j)b\big)=\langle f_j b,f_i\rangle
   =\delta_{ij}\tau(q_i b).
\]
Since bounded $b$ separate the elements of $L^1(N_0)$, this is \eqref{eq:orthogonal}.
\end{proof}

\begin{definition}
An operator in $\mathcal A$ is \emph{trace-compact} if it belongs to the norm-closed ideal generated by projections of finite $\mathrm{Tr}$.
\end{definition}

\begin{lemma}\label{lem:compact}
An operator $Y\in\mathcal A$ is trace-compact if and only if $1_{(\epsilon,\infty)}(|Y|)$ has finite trace for each $\epsilon>0$.
\end{lemma}
\begin{proof}
For $e=1_{(\epsilon,\infty)}(|Y|)$ we have $\|Y-Ye\|\le\epsilon$, proving sufficiency. Conversely a product $UqV$ with $\mathrm{Tr}(q)<\infty$ has finite right support by polar decomposition of $qV$. The join of finitely many such supports still has finite trace. Hence if $Y$ is trace-compact there exists $Z=Zq$ with $\mathrm{Tr}(q)<\infty$ and $\|Y-Z\|<\epsilon/2$. For $f\in e\mathcal K$ we obtain
\[
 \|Z\|\,\|qf\|\ge\|Zf\|\ge(\epsilon/2)\|f\|.
\]
Thus $qe$ is injective on $e\mathcal K$ and its polar decomposition gives $\mathrm{Tr}(e)\le\mathrm{Tr}(q)$.
\end{proof}

For $g\in G$ let $u_g\in L^\infty(X)$ be a simultaneous eigenfunction of the normal action with frequency $g$ and modulus one on its essential support, zero elsewhere, with maximal support. As in Lemma~\ref{lem:covariance}, we take the phase on the first nonzero member of a dense sequence in the eigenspace, taking $u_g=0$ if the space vanishes. Set
\[
 e_g=|u_g|^2,\qquad \nu(g)=\int_X e_g\,d\mu .
\]
Here $e_g$ is invariant under $G$. The $g$-subspace of $\mathcal K$ for $T|_G$ is $u_g L^2(N_0)$, as follows on each $x$-section or by multiplication by $\bar u_g$.

\begin{lemma}\label{lem:band}
For a bounded Borel set $\Delta\subset L$ and any translate $\Delta+w$ within $L$, the joint spectral projection in the variable $s+\theta$ onto $g+w+\Delta$ has trace
\begin{equation}\label{eq:band}
 \mathrm{Tr}\,1_{g+w+\Delta}(s+\theta)=|\Delta|\,\nu(g).
\end{equation}
Also $\nu(0)=1$ and
\begin{equation}\label{eq:supports}
 \nu(g_1)+\nu(g_2)\le 1+\nu(g_1+g_2)
\end{equation}
for all $g_1,g_2\in G$.
\end{lemma}
\begin{proof}
The projection in \eqref{eq:band} is the tangential band $Q=1_{w+\Delta}(l)$ restricted to the normal $g$-eigenspace. The right $N_0$-linear map $\iota_g:L^2(N_0)\to\mathcal K$, $\iota_g f=u_g f$, has adjoint $\iota_g^* h=E_G(\bar u_g h)$. Thus $\iota_g\iota_g^*$ is the normal $g$-projection and commutes with $Q$. Consequently $Q\iota_g$ is a partial isometry onto the joint subspace, with initial projection $\iota_g^*Q\iota_g$ given by left multiplication by $\bar u_g Q u_g\in N_0$. By the trace normalization, the desired trace equals
\[
 \tau(\bar u_g Q u_g)=\tau(Q e_g Q)=\|e_g Q\|_{2,\tau}^2=|\Delta|\nu(g),
\]
where the kernel formula and Plancherel give the last equality.

The constant function has full support at zero. The product $u_{g_1}u_{g_2}$ transforms with frequency $g_1+g_2$ and has modulus one on the intersection of the two supports, of measure at least $\nu(g_1)+\nu(g_2)-1$. Maximality of the support at the sum frequency gives \eqref{eq:supports}.
\end{proof}

\section{A conditional Gram estimate}\label{sec:gram}

Crossing a third facet introduces a normal direction transverse to the first. To compare these directions we need estimates on whole families of vectors, with constants independent of the family size.
Fix a line $\alpha\subset G$. For a row $\mathbf f=(f_1,\ldots,f_k)$ in $L^2(N)$ put
\[
 X_{\mathbf f}=E_\alpha(\mathbf f^*\mathbf f),\qquad c(\mathbf f)=\|X_{\mathbf f}\|_2^{1/2}.
\]
This positive Gram matrix belongs to $L^1$ and we allow $c(\mathbf f)=\infty$. For another row $\mathbf h$ of the same size, with both quantities finite, we use
\begin{equation}\label{eq:gram}
 \|E_\alpha(\mathbf f^*\mathbf h)\|_2\le c(\mathbf f)c(\mathbf h).
\end{equation}
To verify \eqref{eq:gram}, form the conditional Gram matrix of the concatenated row $(\mathbf f,\mathbf h)$. It is positive. For bounded diagonal blocks, positivity factors its off-diagonal block as $X_{\mathbf f}^{1/2} U X_{\mathbf h}^{1/2}$ for a contraction $U$. Hölder's inequality with exponents $4,4$ gives \eqref{eq:gram}. In general, compress by the meet of the two spectral projections of $X_{\mathbf f},X_{\mathbf h}$ below a common cutoff. These projections increase to $1$, the compressed diagonal blocks are bounded and their $L^2$ norms do not increase. The compressions converge in $L^1$. Testing against bounded $L^2$ vectors shows that the $L^2$ norm is lower semicontinuous under this convergence. This proves \eqref{eq:gram}.

Expansion of $X_{\mathbf f+\mathbf h}$ and \eqref{eq:gram} give the triangle inequality for $c$. The same lower semicontinuity argument applies to $c$ under row $L^2$ convergence, since then the Gram matrices converge in $L^1$.

Left multiplication by $b\in N$ costs at most $\|b\|_\infty$ in $c$, by positivity. Each $T_y$ preserves $c$ by \eqref{eq:translation}. In particular the strong integral for $M$ gives
\[
 c(M\mathbf f)\le \left(\int\|B_y\|\,dy\right)c(\mathbf f),
\]
by approximating with finite sums. Operators act entrywise on rows throughout.

\Needspace{7\baselineskip}
\begin{proposition}[Half-space estimate]\label{prop:half}
For every open or closed spectral half-space projection $P$ in the variable $s+\theta$,
\[
 c(P\mathbf f)\le Cc(\mathbf f)
\]
with an absolute constant independent of the row size, the half-space and the line $\alpha$.
\end{proposition}
\begin{proof}
We first prove the estimate for bounded entries with separated spectra and then approximate, keeping track of the frequency zero.

Choose $v\in\mathbb R^d$ and $h\in\mathbb R$ so the relevant one-parameter group is
\[
 S_t=e^{-2\pi iht}T_{tv}
\]
and the desired projection is for the positive half-line, with zero included or not. Write $\rho_t=\sigma_{t v_G}$, acting also on matrices. The key identity is
\begin{equation}\label{eq:product}
 (S_t f)^* S_t g=\rho_t(f^*g).
\end{equation}

\emph{Spectral support.}
Write $\mathrm{spec}_S f$ for the closed support of the scalar spectral measure of $f$ under $S$. For $f,g\in N\cap L^2(N)$ of compact $S$-spectrum,
\[
 \mathrm{spec}_\rho(f^*g)\subseteq \mathrm{spec}_S g-\mathrm{spec}_S f .
\]
To see this, the continuous $L^1$-valued function $(t,u)\mapsto(S_t f)^* S_u g$ has distributional Fourier support in $(-\mathrm{spec}_S f)\times\mathrm{spec}_S g$ by testing against tensor products and using the spectral theorem. For compact Fourier support, restriction to the diagonal pushes the Fourier transform forward by addition, by Fourier inversion for compactly supported distributions. By \eqref{eq:product} the restriction is $t\mapsto\rho_t(f^*g)$. Since $f^*g\in L^2$ as well, testing against bounded $L^2$ elements gives the asserted spectral support in $L^2$. The expectation $E_\alpha$ commutes with $\rho$ and preserves this support inclusion.

\emph{Separated spectra.}
Suppose $\mathbf f=\mathbf f_++\mathbf f_-$ with bounded $L^2$ entries, $P\mathbf f=\mathbf f_+$, and compact $S$-spectra with the spectrum of $\mathbf f_+$ strictly above that of $\mathbf f_-$. Here the spectrum of a row is the union over its entries. Then $E_\alpha(\mathbf f_-^*\mathbf f_+)$ has strictly positive $\rho$-spectrum and its adjoint has strictly negative spectrum.

For $Y=X_{\mathbf f_+}$ and $Z=E_\alpha(\mathbf f^*\mathbf f_+)$ we have $Z=Y+E_\alpha(\mathbf f_-^*\mathbf f_+)$ and $Z^*=Y+E_\alpha(\mathbf f_+^*\mathbf f_-)$. Writing $Q_I$ for the spectral projections of $\rho$, the cross terms disappear in the splitting
\[
 Y=Q_{(-\infty,0]} Z + Q_{(0,\infty)} Z^* .
\]
Here the first summand accounts for any mass at zero. By \eqref{eq:gram},
\[
 c(\mathbf f_+)^2=\|Y\|_2\le2\|Z\|_2\le2c(\mathbf f)c(\mathbf f_+),
\]
giving the bound $c(P\mathbf f)\le2c(\mathbf f)$.

\emph{Removing separation.}
For a bounded $L^2$ row let $\mathbf f^{(j)}$ be the row obtained by multiplying its $S$-spectrum by
\[
 \chi(\xi/j)-\chi(j\xi)+1_{\{0\}}(\xi),
\]
where $\chi$ is smooth, compactly supported and one near zero. The two smooth terms have inverse Fourier transforms of uniformly bounded $L^1$ norm by rescaling. The zero projection is a strong limit of Cesàro averages. Since $S_t$ preserves $c$ by \eqref{eq:product}, the triangle inequality and lower semicontinuity give $c(\mathbf f^{(j)})\le C_0 c(\mathbf f)$ for an absolute $C_0$ after fixing $\chi$. All entries remain bounded because $S_t$ preserves the operator norm and bounded balls are closed under $L^2$ convergence.

The difference of the smooth terms vanishes near zero, so it splits into smooth positive and negative frequency parts with separated compact supports for each $j$. Their inverse transforms are integrable, so each part has bounded entries. Assign the zero projection to the side prescribed by $P$. The preceding estimate gives $c(P\mathbf f^{(j)})\le2C_0c(\mathbf f)$. The multiplier converges boundedly to one at every frequency. Thus $\mathbf f^{(j)}\to \mathbf f$ in $L^2$, and the result follows by lower semicontinuity.

\emph{General entries.}
For any $L^2$ row, left truncation by $e_j=1_{[0,j]}(\mathbf f\mathbf f^*)$ gives a bounded row $e_j\mathbf f\to \mathbf f$ in $L^2$. Since $\mathbf f^*e_j \mathbf f\le \mathbf f^*\mathbf f$, positivity gives $X_{e_j\mathbf f}\le X_{\mathbf f}$ and hence $c(e_j\mathbf f)\le c(\mathbf f)$. A final application of lower semicontinuity completes the proof.
\end{proof}

\section{Transverse blocks are trace-compact}

Let $\mathcal D$ be the unital norm-closed star algebra generated by $M$ and the half-space spectral projections. It includes all Boolean combinations of polyhedral spectral cutoffs. Every finite polynomial $W$ in the generators satisfies
\begin{equation}\label{eq:polynomial}
 c(W\mathbf f)\le C_W c(\mathbf f)
\end{equation}
by Proposition~\ref{prop:half} and the preceding estimate for $M$. The constant is independent of the row size.

\begin{proposition}\label{prop:transverse}
For distinct lines $\alpha,\beta\subset G$, take the projections $R_\alpha,R_\beta$ onto \emph{any single character} of each respective line for the action $T$. Let $Q$ be a finite-measure tangential spectral band of $l$. Then
\begin{equation}\label{eq:compact}
 Q R_\alpha W R_\beta\quad\text{is trace-compact for every } W\in\mathcal D .
\end{equation}
\end{proposition}
\begin{proof}
It suffices by norm closure to prove this for a finite polynomial. If the spectral projection of the absolute value of this block on $(\epsilon,\infty)$ had infinite trace for some $\epsilon>0$, its range would lie in the range of $R_\beta$. By Proposition~\ref{prop:dimension} it would contain the entries of rows $\mathbf f=(f_i)$ as in \eqref{eq:orthogonal}, with $\mathfrak m=\sum_i\tau(q_i)$ arbitrarily large. If $\chi$ is the character defining $R_\beta$, then for $g\in\beta$,
\[
 \sigma_g(f_i^* f_j)=(T_g f_i)^*T_g f_j
   =\overline{\chi(g)}\chi(g) f_i^*f_j=f_i^*f_j.
\]
Thus $E_\beta$ fixes every entry of the Gram matrix. By \eqref{eq:expectation} and \eqref{eq:orthogonal},
\[
 X_{\mathbf f}=\mathrm{diag}(q_i),\qquad c(\mathbf f)^2=\sqrt{\mathfrak m} .
\]
Put $Z=Q R_\alpha W \mathbf f$. The projection $R_\alpha$ is a strong limit of averages of $T$ along $\alpha$ weighted by the conjugate character. Consequently $c(R_\alpha \mathbf f')\le c(\mathbf f')$ for every row, by lower semicontinuity. Left multiplication by $Q$ is also contractive in $c$. Since $Q$ commutes with $R_\alpha$, all entries of $Z$ have the same $\alpha$ character. This makes $Z^*Z$ invariant under $\alpha$ and hence equal to its conditional expectation. By \eqref{eq:polynomial} we obtain
\[
 \|ZZ^*\|_2=\|Z^* Z\|_2=c(Z)^2\le C_W^2\sqrt{\mathfrak m} .
\]
On the chosen spectral subspace the block is bounded below by $\epsilon$, and $\sum_i\|f_i\|_2^2=\mathfrak m$. The output $ZZ^*$ is supported by $Q$ in $N$. Cauchy--Schwarz for the trace $\tau$ on $N$ now gives
\[
 \epsilon^2 \mathfrak m \le \tau(ZZ^*)\le \sqrt{\tau(Q)}\, C_W^2\sqrt{\mathfrak m} .
\]
Since $\tau(Q)$ is the finite measure of the band, this contradicts arbitrarily large $\mathfrak m$. Lemma~\ref{lem:compact} gives \eqref{eq:compact} for each polynomial, hence for its norm limits.
\end{proof}

\section{The second boundary limit}

Fix a facet $F$ and a ridge $J_0$ of $K$ in that facet, using relative interiors. Take $p\in J_0$, $n$ the unit inward normal to $F$, and $m$ its unit inward normal to $J_0$ \emph{within} $F$. Use
\[
 G=\mathrm{span}(n,m),\qquad L=G^\perp
\]
in the preceding sections, with coordinates in $G$ ordered as $(n,m)$. Measure positions from $p$. The opposite facet $F'$ is the central reflection of $F$. The normal coordinates of points of $F$ range between $(0,0)$ and $(0,b)$ for some $b>0$. Those of $F'$ range between $(a,c-b)$ and $(a,c)$ for some $a>0$ and $c\in\mathbb R$. Write
\[
 g_0=(0,0),\quad g_1=(0,b),\quad
 g_2=(a,c-b),\quad g_3=(a,c).
\]
Denote the upper ridge of $F$ by $J_1$, using the empty set if this support face in $F$ has smaller dimension. Let $J_2,J_3$ be the central reflections of $J_1,J_0$, respectively. Thus $J_i-p\subset g_i+L$.

Write $R_i=1_{J_i-p}(s+\theta)$, with $R_i=0$ for an empty face, and set $\alpha=\mathbb R n$. By Lemma~\ref{lem:band}, every $R_i$ has finite trace. Consider the parameters
\[
 t=p+s+\epsilon m+\delta n.
\]
We first take the limits $\delta\to0^+$ and $\delta\to0^-$, denoted by $\mathrm{in}$ and $\mathrm{out}$, and then let $\epsilon$ tend to zero from the side $j\in\{+,-\}$.

\begin{proposition}[Crossing a ridge]\label{prop:ridge}
For each $j$ the limiting cutoffs satisfy
\begin{equation}\label{eq:ridge}
 P_j^{\rm in}=C_j+A_j,\qquad P_j^{\rm out}=C_j+D_j,\qquad
 \|P_j^{\rm in}-M\|,\ \|P_j^{\rm out}-M\|\le\gamma<1,
\end{equation}
where $C_j,A_j,D_j$ are mutually orthogonal spectral projections in $\mathcal D$. The facet terms satisfy
\begin{equation}\label{eq:shifts}
 A_+-A_-=R_0-R_1,\qquad D_+-D_-=R_2-R_3.
\end{equation}
Each $A_j,D_j$ is supported in a bounded tangential band and at a single character of $\alpha$. The difference $C_+-C_-$ is supported on a finite union of spectral hyperplanes, each corresponding to a single character of some line $\beta\subset G$ distinct from $\alpha$.
\end{proposition}
\begin{proof}
In the joint spectral variable $\xi=s+\theta$, define $C_j,A_j,D_j$ by the respective one-sided limits as $\epsilon\to0$ from side $j$ of
\[
 1_\Omega(p+\xi+\epsilon m),\qquad
 1_F(p+\xi+\epsilon m),\qquad
 1_{F'}(p+\xi+\epsilon m).
\]
Each test is a Boolean combination of finitely many linear inequalities. Its one-sided limit is determined by their values at zero and, in case of equality, by their slopes. Thus the limits exist and the resulting projections belong to $\mathcal D$. Disjointness for each $\epsilon$ gives mutual orthogonality. Since the facets are bounded and their $n$-coordinates relative to $p$ are $0$ and $a$, respectively, the stated support properties of $A_j,D_j$ follow.

For almost every fixed $\epsilon$, Lemma~\ref{lem:exchange} gives the first crossing in the $\delta$ direction. This follows by Fubini since $(s,\epsilon)$ ranges over the whole supporting plane. For such $\epsilon$ its fiber estimates hold on $\mathcal K$. Now let $\epsilon$ tend to zero through such parameters on each side. Bounded convergence of the symbols gives strong convergence, and \eqref{eq:integral} gives norm continuity of the comparison family uniformly in $s$. This proves \eqref{eq:ridge}.

An affine hyperplane with normal outside $G$ is null for the joint spectral measure. At each $\theta$ its section in $s\in L$ is null, so Fubini applies with the control measure $\kappa$. Thus only boundary faces of dimension $d-2$ parallel to $L$ can contribute to the difference within each facet. All smaller faces lie in hyperplanes with normals outside $G$. For each nonempty ridge the following table records the two one-sided limits of the corresponding facet indicator. The direction of motion for the positive limit is $m$.
\[
 \begin{array}{c|c|c|cc|r}
 \text{ridge}&\text{facet}&\text{position in }G&
 \epsilon\to0^-&\epsilon\to0^+&\text{change}\\ \hline
 J_0&F &(0,0)&0&1&+1\\
 J_1&F &(0,b)&1&0&-1\\
 J_2&F'&(a,c-b)&0&1&+1\\
 J_3&F'&(a,c)&1&0&-1
 \end{array}
\]
At either lower ridge motion in positive $m$ enters the facet, and at the upper one it leaves. Reflection exchanges lower and upper ridges, giving the signs in \eqref{eq:shifts}.

The difference $C_+-C_-$ is supported spectrally on the union of the supporting planes of other facets, retaining only those with normal in $G$ \emph{not} parallel to $n$. There is no change of the strict interior test across a plane parallel to the motion, and normals outside $G$ give null sets. In the variable $\xi$, each retained plane has an equation $\xi\cdot v=h$ with $v\in G$ transverse to $n$. On that plane the group $T_{tv}$ acts by the single character $e^{2\pi i th}$ of $\beta=\mathbb R v$, as required.
\end{proof}

\section{Trace comparison of the exchanges}

The construction of Lemma~\ref{lem:exchange} gives partial isometries $V_j\in\mathcal D$ with
\[
 V_j^* V_j=A_j,\qquad V_j V_j^*=D_j.
\]
More precisely, $V_j$ is the polar partial isometry of
\[
 \Lambda_j=D_j P_j^{\rm out} M
    (M P_j^{\rm out} M+I-M)^{-1}
     M P_j^{\rm in} A_j .
\]
The two estimates \eqref{eq:ridge} identify the ranges of $P_j^{\rm in}$ and $P_j^{\rm out}$ through the range of $M$. As in Lemma~\ref{lem:exchange}, the resulting quotient map $\Lambda_j$ is an isomorphism of $\operatorname{Ran}A_j$ onto $\operatorname{Ran}D_j$, extended by zero on $\ker A_j$. Thus the positive spectrum of $\Lambda_j^*\Lambda_j$ is separated from zero. Both the inverse and the polar partial isometry belong to the norm-closed algebra by continuous functional calculus.

\begin{lemma}\label{lem:jump}
For the two exchanges just constructed,
\begin{equation}\label{eq:jump}
 V_+-V_-\quad\text{is trace-compact}.
\end{equation}
\end{lemma}
\begin{proof}
First compare $\Lambda_+$ and $\Lambda_-$. We telescope the difference one factor at a time, expanding the change of an inverse by $X^{-1}-Y^{-1}=X^{-1}(Y-X)Y^{-1}$. Any term containing a difference of $A_j$ or $D_j$ is trace-compact by \eqref{eq:shifts}. The common projection $C_j$ enters only through $P_j^{\rm in}$ and $P_j^{\rm out}$, including the latter inside the inverse. A term in which $C_j$ changes therefore retains both outer factors of the product defining $\Lambda_j$. It has the form
\[
 D_i W_1 (C_+-C_-) W_2 A_k,\qquad W_1,W_2\in\mathcal D .
\]
By Proposition~\ref{prop:ridge} we can partition the support of $C_+-C_-$ by the finitely many contributing planes, assigning intersections to the first plane in a fixed ordering. The resulting projections $\Pi_r$ belong to $\mathcal D$. Each is dominated by a character projection $R_{\beta_r}$ for some $\beta_r\ne\alpha$. Also $D_i=D_i Q R_\alpha$ for a finite tangential band $Q$ and the appropriate $\alpha$ character. Each term in the partition therefore factors as
\[
 D_i\big(QR_\alpha W_1 R_{\beta_r}\big)\Pi_r(C_+-C_-) W_2 A_k.
\]
The parenthesized operator is trace-compact by Proposition~\ref{prop:transverse}. Therefore $\Lambda_+$ and $\Lambda_-$ agree modulo this closed ideal. To pass to the polar parts, take a continuous function $\varphi$ on $[0,\infty)$ equal to $t^{-1/2}$ on the positive spectra of both $\Lambda_j^*\Lambda_j$ and zero at $0$. The spectral gaps permit this choice. Since continuous functional calculus commutes with the quotient map, the operators $V_j=\Lambda_j\varphi(\Lambda_j^*\Lambda_j)$ also have the same image in the quotient. This proves \eqref{eq:jump}.
\end{proof}

We next compare the changes in the initial and final projections. Since the individual traces can be infinite we work with kernels of a single operator.

\begin{lemma}\label{lem:index}
If $Y-I$ is trace-compact in $\mathcal A$, then the projections onto $\ker Y$ and $\ker Y^*$ have the same finite trace.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:compact} choose $q$ of finite trace such that
$\|(Y-I)(1-q)\|<1$. In the decomposition by $q,1-q$, write
\[
 Y=\begin{pmatrix}a&b\\ c&d\end{pmatrix}.
\]
The lower diagonal block $d$ is invertible in its corner by a Neumann series. Invertible block triangular operations on the left and right reduce $Y$ to $\operatorname{diag}(a-bd^{-1}c,d)$. These operations preserve the traces of both kernel projections, since the isomorphisms induced on the kernels give partial isometries by polar decomposition. In $q\mathcal A q$ the initial and final projections of the polar part of $a-bd^{-1}c$ have equal trace. Subtracting these finite traces from $\mathrm{Tr}(q)$ proves the assertion.
\end{proof}

\Needspace{12\baselineskip}
\begin{lemma}\label{lem:balance}
The changes in the two pairs of projections satisfy
\begin{equation}\label{eq:balance}
 \mathrm{Tr}(A_+-A_-)=\mathrm{Tr}(D_+-D_-).
\end{equation}
\end{lemma}
\begin{proof}
Consider the operator
\[
 Y=V_+^*V_-+(1-A_+)(1-A_-).
\]
By Lemma~\ref{lem:jump} and \eqref{eq:shifts}, modulo the trace-compact ideal we may replace $V_+$ and $A_+$ by $V_-$ and $A_-$. The result is $I$, so Lemma~\ref{lem:index} applies.

The operator $Y$ maps the two summands for $A_-,1-A_-$ into those for $A_+,1-A_+$, respectively. On the first summand $V_-$ identifies its kernel with the range of $D_-(1-D_+)$. On the second its kernel is the range of $A_+(1-A_-)$. For $Y^*$ we interchange the signs. Equality of kernel traces gives
\[
\begin{aligned}
 &\mathrm{Tr}(D_-(1-D_+))+\mathrm{Tr}(A_+(1-A_-))\\
 &\quad=\mathrm{Tr}(D_+(1-D_-))+\mathrm{Tr}(A_-(1-A_+)).
\end{aligned}
\]
Since all $A_j,D_j$ are commuting spectral projections, collecting the terms gives \eqref{eq:balance}.
\end{proof}

\section{Symmetry within the facets}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Propositions~\ref{prop:poly} and~\ref{prop:area} give a centrally symmetric polytope. In the plane the facets are segments, so their symmetry is automatic. In dimensions $d\ge3$ fix the facet and ridge used above. By Lemma~\ref{lem:band}, $\mathrm{Tr}(R_i)=|J_i|\nu(g_i)$, where $|J_i|$ denotes $(d-2)$-volume. Substituting \eqref{eq:shifts} in Lemma~\ref{lem:balance} gives
\[
 |J_0|\nu(g_0)-|J_1|\nu(g_1)=|J_2|\nu(g_2)-|J_3|\nu(g_3).
\]
Since $\nu(g_0)=1$ and reflection preserves ridge volumes, we obtain
\[
 |J_0|(1+\nu(g_3))=|J_1|(\nu(g_1)+\nu(g_2)).
\]
Since $g_1+g_2=g_3$, \eqref{eq:supports} gives $|J_0|\le |J_1|$. In particular the opposite ridge exists in $F$. Starting from that ridge gives the reverse inequality. The surface area measure of the closed facet in its affine hull is therefore even. Minkowski uniqueness~\cite{Schneider} in that hull proves its central symmetry.

A polytope is a zonotope exactly when all its two-dimensional faces are centrally symmetric~\cite[Proposition 2.5]{ref1}. In dimension two this is symmetry of the polygon itself. In dimension three the two-faces are the facets, and the remaining proper faces are segments and points. Thus in both dimensions the necessary conditions imply that $K$ is a zonotope. The existence theorem of Debernardi and Lev~\cite[Theorem 1.1]{ref1} supplies the converse.
\end{proof}

\Needspace{10\baselineskip}
\section*{Declarations}
\declaration{Formal verification and availability}
The Lean modules \texttt{R403PartI} and \texttt{R403PartII} establish Theorem~\ref{thm:main}, including both low-dimensional criteria. The \href{https://github.com/aadrianvv/kiwi-math-slopdrop/blob/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/formalization/KiwiLean/R403ZonotopeSufficiency.lean}{zonotope module} proves the sufficiency theorem of Debernardi and Lev used for these converses.
The Lean argument constructs the relative trace from frames
where the paper uses a crossed product. It replaces both uses of
Minkowski uniqueness by first-variation arguments based on the
Brunn--Minkowski inequality. The formalization uses an adaptation of
\href{https://github.com/hojonathanho/isoperimetric/tree/29768f8beeaf17295cdf3853d37da35d7e2b0a5f}{Jonathan Ho's Lean proof of the Brunn--Minkowski inequality}
under the Apache~2.0 licence.

The \href{https://github.com/aadrianvv/kiwi-math-slopdrop/blob/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/formalization/R403-LEAN-SCOPE.md}{formalization notes}
for the archived notes on the \href{https://github.com/aadrianvv/kiwi-math-slopdrop/blob/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/results/analysis-probability-and-optimization/r403-riesz-bases-convex-domains/PROOF.md}{body} and its \href{https://github.com/aadrianvv/kiwi-math-slopdrop/blob/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/results/analysis-probability-and-optimization/r403-riesz-bases-convex-domains/FACETS.md}{facets}~\cite{Archive}
give the precise scope and sources of the Lean proof.

To accommodate Hexagon's file-count limit, the sources of the
242 project modules are stored
as JSON data in \path{anc/formalization/sources.json}. Running
\texttt{python3 anc/replay.py} from the extracted ZIP's root directory
automatically reconstructs the original source files, verifies their
SHA-256 checksums and replays the proofs.

The file \path{anc/chronology.json} contains the earlier texts
and the GitHub record of the merge of 14~December 2026
(commit \texttt{3118f7bb25}).

\Needspace{18\baselineskip}
\provenance
This paper adapts the proof in my archive~\cite{Archive}, whose mathematical
texts are licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

I asked small swarms of AI agents to identify open problems in
mathematics and try to solve them. OpenAI's GPT-6.3 and GPT-6.2 Astra
agents did most of the work on the proofs, formalized the results in
Lean and drafted and revised the manuscript. I credit the agents with
all the key new ideas. Anthropic's Claude Fable 5.2
reviewed the arguments and the exposition.

I am an MSc student in mathematics and am not affiliated with any
research group. This topic is outside my area of expertise, and I do
not understand most of the arguments in this paper. Nevertheless, I
had independent agents check the arguments line by line and later
had them formalize the theorems in Lean, so I believe that what I present is correct.

Other models helped maintain the repository. \par\smallskip
An earlier draft of this paper appeared in version~4.0.0 of the archive on 31 December 2026 (\doiref{10.5281/zenodo.25844374}).

\funding
I received no external funding for this work and have no competing
interests to declare.\par

\end{document}